\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathcal F}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Lipzero}{\operatorname{Lip}_0}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cct}{C_c^\infty}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm d}

\title[Dimension of Euclidean Lipschitz-free spaces]{The dimension of a Euclidean space is determined by the isomorphic structure of its Lipschitz-free space}
\author[Samir Hamad]{Samir Hamad}
\address{Mathematisches Seminar, Christian-Albrechts-Universit\"at zu Kiel, Kiel, Germany}
\email{hamad@math.uni-kiel.de}
\date{November 25, 2026}
\subjclass[2020]{Primary 46B03; Secondary 46E15, 46B20.}
\keywords{Lipschitz-free space, linear embedding, Euclidean dimension, vector measures, oscillatory tests}

\begin{document}
\begin{abstract}
We prove that the real Lipschitz-free space $\F(\R^m)$ embeds
isomorphically into $\F(\R^n)$ if and only if $m\leq n$.
Consequently, the Lipschitz-free spaces over Euclidean spaces of different
positive dimensions are not linearly isomorphic.
\end{abstract}
\maketitle

\section{Introduction}

Let $(M,d_M,0)$ be a pointed metric space. We denote by $\Lipzero(M)$
the real Banach space of all Lipschitz functions $f:M\to\R$ satisfying
$f(0)=0$, endowed with the norm
\[
 \norm{f}_{\Lip}
 :=\Lip(f)
 =\sup_{\substack{x,y\in M\\x\neq y}}
   \frac{|f(x)-f(y)|}{d_M(x,y)}.
\]
For each $x\in M$, let $\delta_x\in\Lipzero(M)^*$ be the evaluation
functional given by $\delta_x(f)=f(x)$. The Lipschitz-free space over
$M$ is defined as
\[
 \F(M)
 :=\overline{\operatorname{span}\{\delta_x:x\in M\}}
 ^{\norm{\cdot}_{\Lipzero(M)^*}}.
\]
The identity
\[
 \norm{\delta_x-\delta_y}=d_M(x,y),
 \qquad x,y\in M,
\]
shows that the canonical map $x\mapsto\delta_x$ is an isometric
embedding of $M$ into $\F(M)$. Moreover, the canonical pairing
\[
 \pair{\delta_x}{f}=f(x),
 \qquad x\in M,\quad f\in\Lipzero(M),
\]
identifies $\F(M)^*$ isometrically with $\Lipzero(M)$.

Throughout this paper, $\R^d$ is equipped with the Euclidean metric
and distinguished point $0$, and we write
\[
 X_d:=\F(\R^d,0).
\]

The question of whether $X_m$ and $X_n$ are linearly isomorphic for
distinct integers $m,n\geq2$ is explicitly raised in
\cite[Section~8.1]{CDT} and \cite[Section~1]{Aliaga}.
For $n\leq m$, the canonical coordinate inclusion
$\R^n\hookrightarrow\R^m$ and the corresponding coordinate
projection $\R^m\to\R^n$ induce an isometric embedding of $X_n$
into $X_m$ whose range is complemented by a projection of norm one.
Furthermore, by a theorem of Kaufmann
\cite[Theorem~3.1]{Kaufmann}, one has
\[
 X_d\cong\ell_1(X_d).
\]
Consequently, the Pe\l czy\'nski decomposition method reduces the
isomorphism problem to the existence of a complemented embedding
in the reverse direction. The nonembedding result for a one-dimensional target was already known.
The planar earthmover theorem of Naor and Schechtman~\cite{NaorSchechtman}
implies that $X_2$ does not embed isomorphically into
$X_1$, which is linearly isometric to $L_1(\mathbb{R})$.
Since $X_m$ contains a linearly isometric copy of $X_2$ for every
$m\geq 2$, the same conclusion holds for all $m>n=1$.

For distinct dimensions, the dimension result of Perneck\'a and
Sp\v ev\'ak \cite[Observation~2.1(ii) and Corollary~4.4]{PS}
already rules out isomorphisms that map the algebraic span of the
evaluation functionals onto the corresponding algebraic span.
Our main result removes this additional hypothesis and, more
strongly, excludes any isomorphic embedding of $X_m$ into $X_n$
whenever $m>n$.

\begin{theorem}\label{thm:main}
Let $m,n\in\N$ be positive. The following conditions are equivalent:
\begin{enumerate}
\item $m\leq n$;
\item $X_m$ admits a complemented isometric embedding into $X_n$;
\item $X_m$ admits an isomorphic linear embedding into $X_n$.
\end{enumerate}
In particular, $X_m\cong X_n$ if and only if $m=n$.
\end{theorem}

We establish a more precise operator statement. Fix a bounded open ball
$U\subset\R^m$ and a nonnegative function $\rho\in\cct(U)$ with
$\int_U\rho(x)\dd x=1$. For $\xi\in S^{m-1}$ and $k\in\N$, define
\begin{equation}\label{eq:wave}
 F_{k,\xi}(x)=\rho(x)\xi\cos(k\xi\cdot x),\qquad
 \mu_{k,\xi}=\int_{\R^m}(-\diver F_{k,\xi})(x)\delta_x\dd x\in X_m.
\end{equation}
The integral is a Bochner integral. Its existence follows from the
continuity of $x\mapsto\delta_x$ and the compact support of the smooth
scalar density. In the following theorem, almost every direction refers
to the usual surface measure on $S^{m-1}$.

\begin{theorem}\label{thm:oscillation}
Suppose $1\leq n<m$ and $J:X_m\to X_n$ is bounded and linear.
For every $U$ and $\rho$ as above,
\begin{equation}\label{eq:vanishing}
  \lim_{k\to\infty}\norm{J\mu_{k,\xi}}=0
  \quad\text{for almost every }\xi\in S^{m-1}.
\end{equation}
On the other hand, for every $\xi\in S^{m-1}$,
\begin{equation}\label{eq:normbounds}
  \norm{\mu_{k,\xi}}\leq 1,
  \qquad \liminf_{k\to\infty}\norm{\mu_{k,\xi}}\geq\tfrac12.
\end{equation}
\end{theorem}

\section{Preliminaries and a vector-measure representation}

For a scalar function $g$ defined at $0$, write $g^\circ=g-g(0)$.
Gradients are column vectors, and the notation $\norm{\nabla g}_\infty$
uses the Euclidean vector norm. For a Lipschitz function on $\R^d$,
Rademacher's theorem gives its a.e. gradient, with essential supremum
bounded by its Lipschitz constant. For smooth $g$, the Lipschitz constant
is exactly $\norm{\nabla g}_\infty$.

\begin{lemma}[A norming family of smooth tests]\label{lem:norming}
For every $d\geq1$ and $u\in X_d$,
\begin{equation}\label{eq:norming}
 \norm{u}=\sup\bigl\{|\pair{u}{g^\circ}|:
      g\in\cct(\R^d),\ \norm{\nabla g}_\infty\leq1\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
The norm-controlled approximation in the proof of
\cite[Lemma~2.2]{APPP}, followed by standard mollification
(cf.~\cite[Proposition~3.1(iii)]{CKK}), shows that the indicated smooth
tests are weak$^*$-dense in the unit ball of $\Lipzero(\R^d)$.
The assertion follows by duality.
\end{proof}

\begin{lemma}[Representation on smooth gradients]\label{lem:measure}
Let $U\subset\R^m$ be a bounded open set. For every bounded linear map
$T:\Lipzero(\R^n)\to\Lipzero(\R^m)$, there exist a finite positive
Radon measure $\lambda$ on $U\times\R^n$ and a bounded measurable
matrix field $B:U\times\R^n\to\R^{m\times n}$ such that the first
marginal of $\lambda$ is absolutely continuous with respect to Lebesgue
measure. For all $\alpha\in\cct(U)$ and $g\in\cct(\R^n)$,
\begin{equation}\label{eq:representation}
 \int_U\alpha(x)\nabla(Tg^\circ)(x)\dd x
  =\int_{U\times\R^n}\alpha(x)B(x,z)\nabla g(z)\dd\lambda(x,z).
\end{equation}
\end{lemma}
\begin{proof}
Let $V=C_0(\R^n;\R^n)$ be the space of continuous vector fields
vanishing at infinity, equipped with the supremum norm, and set
\[
 E=\overline{\{\nabla g:g\in\cct(\R^n)\}}^{\norm{\cdot}_\infty}
 \subseteq V.
\]
For each $i=1,\dots,m$, the linear map
\[
 S_i(\nabla g)=\partial_i(Tg^\circ)|_U
\]
is well defined on the space of smooth compactly supported gradients.
Since
\[
 \norm{S_i(\nabla g)}_\infty
 \leq\norm{T}\Lip(g)
 =\norm{T}\norm{\nabla g}_\infty,
\]
it extends to a bounded linear map $S_i:E\to L^\infty(U)$.

Given an $E$-valued simple function
\[
 H(x)=\sum_{j=1}^r\mathbf{1}_{A_j}(x)v_j,
\]
where the $A_j\subseteq U$ are pairwise disjoint measurable sets
and $v_j\in E$, define
\[
 L_i(H)=\sum_{j=1}^r\int_{A_j}S_i(v_j)(x)\dd x.
\]
By refining partitions, one sees that $L_i$ is well defined and linear.
Moreover,
\begin{equation}\label{eq:L1bound}
 |L_i(H)|
 \leq\norm{T}\sum_{j=1}^r|A_j|\norm{v_j}_\infty
 =\norm{T}\int_U\norm{H(x)}_\infty\dd x,
\end{equation}
where $|\cdot|$ denotes Lebesgue measure.
Thus $L_i$ extends by density to $L^1(U;E)$ and, by the
Hahn--Banach theorem, to $L^1(U;V)$ with the same bound.
We retain the notation $L_i$ for this extension.

Every $H\in C_0(U\times\R^n;\R^n)$ can be identified with the
Bochner integrable function $x\mapsto H(x,\cdot)\in V$.
By \eqref{eq:L1bound},
\[
 |L_i(H)|
 \leq\norm{T}\int_U\norm{H(x,\cdot)}_\infty\dd x
 \leq |U|\norm{T}\norm{H}_\infty.
\]
The Riesz representation theorem, applied coordinatewise, therefore
provides a finite $\R^n$-valued Radon measure $K_i$ on
$U\times\R^n$ such that
\[
 L_i(H)=\int_{U\times\R^n}H(x,z)\cdot\dd K_i(x,z)
\]
for every $H\in C_0(U\times\R^n;\R^n)$.

Let $|K_i|$ denote the total variation of $K_i$ with respect to the
Euclidean norm. For every open set $W\subseteq U$ and every
$H\in C_c(W\times\R^n;\R^n)$ with $\norm{H}_\infty\leq1$,
extended by zero outside $W\times\R^n$, inequality
\eqref{eq:L1bound} gives $|L_i(H)|\leq\norm{T}|W|$.
By the characterization of total variation on open sets,
\begin{equation}\label{eq:marginal}
 |K_i|(W\times\R^n)\leq\norm{T}|W|.
\end{equation}
By outer regularity, this inequality extends to all Borel
sets $W\subseteq U$.

Set
\[
 \lambda=\sum_{i=1}^m|K_i|,
 \qquad b_i=\frac{\mathrm dK_i}{\mathrm d\lambda},
\]
and define $B(x,z)\in\R^{m\times n}$ to be the matrix whose
$i$th row is $b_i(x,z)^{\mathsf T}$.
Since $|K_i|\leq\lambda$, we have $|b_i|\leq1$ $\lambda$-a.e.
Thus, after modification on a $\lambda$-null set, $B$ is bounded
and measurable. Furthermore, by \eqref{eq:marginal},
\[
 \lambda(W\times\R^n)
 =\sum_{i=1}^m|K_i|(W\times\R^n)
 \leq m\norm{T}|W|
\]
for every Borel set $W\subseteq U$. Hence the first marginal
of $\lambda$ is absolutely continuous with respect to
Lebesgue measure.

Finally, fix $\alpha\in\cct(U)$ and $g\in\cct(\R^n)$.
The field
\[
 H(x,z)=\alpha(x)\nabla g(z)
\]
belongs to $C_c(U\times\R^n;\R^n)$ and, when viewed as the
function $x\mapsto\alpha(x)\nabla g$, also to $L^1(U;E)$.
By the original definition of $L_i$ and approximation of
$\alpha$ by simple functions, we obtain
\[
 \begin{aligned}
 \int_U\alpha(x)\partial_i(Tg^\circ)(x)\dd x
 &=\int_U\alpha(x)S_i(\nabla g)(x)\dd x\\
 &=L_i(H)\\
 &=\int_{U\times\R^n}
       \alpha(x)\nabla g(z)\cdot\dd K_i(x,z)\\
 &=\int_{U\times\R^n}
       \alpha(x)b_i(x,z)^{\mathsf T}\nabla g(z)
       \dd\lambda(x,z).
 \end{aligned}
\]
Combining these identities for $i=1,\dots,m$ yields
\eqref{eq:representation}.
\end{proof}
\section{Localization of oscillatory gradients}

\begin{lemma}\label{lem:localization}
Let $T,U,\lambda,B$ be as in Lemma~\ref{lem:measure}, and fix
$\xi\in S^{m-1}$. Let $g_k\in\cct(\R^n)$ satisfy
$\norm{\nabla g_k}_\infty\leq1$, and put $f_k=g_k^\circ$ and
\[
 h_k(x,z)=\cos(k\xi\cdot x)\nabla f_k(z).
\]
If $h$ is a weak-star limit of a subsequence of $(h_k)$ in
$L^\infty(\lambda;\R^n)$, then
\begin{equation}\label{eq:polar}
       B(x,z)h(x,z)\in\R\xi
       \quad\text{for }\lambda\text{-almost every }(x,z).
\end{equation}
\end{lemma}
\begin{proof}
For any $v\in\R^m$ with $v\cdot\xi=0$, we will prove that
\begin{equation}\label{eq:localized}
 \lim_{k\to\infty}\int\alpha(x)\beta(z)
            v^{\mathsf T} B(x,z)h_k(x,z)\dd\lambda(x,z)=0
\end{equation}
for every $\alpha\in\cct(U)$ and $\beta\in\cct(\R^n)$.
Since $f_k(0)=0$ and $\Lip(f_k)\leq1$, we have $|f_k(z)|\leq|z|$.
By the product rule,
\begin{equation}\label{eq:product}
 \beta\nabla f_k=\nabla(\beta f_k)-f_k\nabla\beta.
\end{equation}
Denote the integral in \eqref{eq:localized} by $I_k$.
Substituting the definition of $h_k$ and using
\eqref{eq:product}, we obtain
\[
 I_k=A_k-C_k,
\]
where
\[
 \begin{aligned}
 A_k&=\int_{U\times\R^n}
 \alpha(x)\cos(k\xi\cdot x)v^{\mathsf T}B(x,z)
 \nabla(\beta f_k)(z)\dd\lambda(x,z),\\
 C_k&=\int_{U\times\R^n}
 \alpha(x)\cos(k\xi\cdot x)v^{\mathsf T}B(x,z)
 f_k(z)\nabla\beta(z)\dd\lambda(x,z).
 \end{aligned}
\]
We show that both terms converge to zero.

Let $H_k=T((\beta f_k)^\circ)$. The Lipschitz constants
of $H_k$ are uniformly bounded, since
\[
 \Lip(\beta f_k)
 \leq\norm{\beta}_\infty+
 \sup_{z\in\R^n}|z|\,|\nabla\beta(z)|.
\]
Moreover, $H_k(0)=0$, so the functions $H_k$ are
uniformly bounded on compact sets.

Since $\beta f_k\in\cct(\R^n)$ and
$x\mapsto\alpha(x)\cos(k\xi\cdot x)$ belongs to $\cct(U)$,
we may apply \eqref{eq:representation} to obtain
\[
 \begin{aligned}
 A_k
 &=\int_U\alpha(x)\cos(k\xi\cdot x)
 v^{\mathsf T}\nabla H_k(x)\dd x\\
 &=\int_U\alpha(x)\cos(k\xi\cdot x)
 \partial_v H_k(x)\dd x,
 \end{aligned}
\]
where $\partial_v H_k=v^{\mathsf T}\nabla H_k$
denotes the directional derivative in the direction $v$,
defined almost everywhere.
Integration by parts in the $v$ direction, using $v\cdot\xi=0$, gives
\[
 A_k=-\int_U (\partial_v\alpha)(x)\cos(k\xi\cdot x)H_k(x)\dd x.
\]
As $\partial_\xi\sin(k\xi\cdot x)=k\cos(k\xi\cdot x)$,
a further integration by parts yields
\begin{align*}
 |A_k|\leq\frac1k\bigl(&\norm{\partial_\xi\partial_v\alpha}_{L^1(U)}
           \sup_{\supp\alpha}|H_k|\\
       &+\norm{\partial_v\alpha}_{L^1(U)}\Lip(H_k)\bigr)
       \longrightarrow0.
\end{align*}
All integrations by parts are in the distributional sense; the compact
support of $\alpha$ in $U$ removes boundary terms.
It remains to show that
\begin{equation}\label{eq:remainder}
 C_k\longrightarrow0.
\end{equation}

If $K=\supp\nabla\beta$ is empty there is nothing to prove. Otherwise
$K$ is compact, and the restrictions $f_k|_K$ form a relatively compact
subset of $C(K)$ by the Arzel\`a--Ascoli theorem. For each fixed
$a\in C(K)$, the signed measure
\[
 \dd\nu_a(x,z)=\alpha(x)a(z)
          v^{\mathsf T}B(x,z)\nabla\beta(z)\dd\lambda(x,z)
\]
is interpreted as zero outside $U\times K$. Its pushforward by
$(x,z)\mapsto x$ is a finite signed measure absolutely continuous with
respect to Lebesgue measure, by the first-marginal property of $\lambda$.
Its density, extended by zero outside $U$, is in $L^1(\R^m)$. The
Riemann--Lebesgue lemma therefore gives
\[
 \int\cos(k\xi\cdot x)\dd\nu_a(x,z)\longrightarrow0.
\]
As functions of $a\in C(K)$, these integrals are linear functionals with
norms bounded uniformly in $k$, by
$\norm{\alpha}_\infty|v|\norm{B}_\infty
 \norm{\nabla\beta}_\infty\lambda(U\times\R^n)$.
Their pointwise convergence to zero is thus uniform on the compact
closure of $\{f_k|_K:k\in\N\}$ (use a finite $\varepsilon$-net).
This proves \eqref{eq:remainder}.

Combining the two contributions in \eqref{eq:product} proves
\eqref{eq:localized}. Now pass to the specified weak-star convergent
subsequence. Because $\alpha\beta B^{\mathsf T}v$ is in
$L^1(\lambda;\R^n)$, it follows that
\[
 \int\alpha(x)\beta(z)v^{\mathsf T}B(x,z)h(x,z)\dd\lambda(x,z)=0.
\]
Finite sums of products $\alpha(x)\beta(z)$, with the stated smooth
compact supports, form an algebra separating points and vanishing
nowhere on $U\times\R^n$. By the locally compact version of the
Stone--Weierstrass theorem this algebra is uniformly dense in
$C_0(U\times\R^n)$, and hence dense in $L^1(\lambda)$ by Radon
regularity. It follows that $v^{\mathsf T}Bh=0$ $\lambda$-a.e.
Applying this to a finite basis of $\xi^\perp$ proves \eqref{eq:polar}.
\end{proof}

\section{The dimensional obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:oscillation}]
For $f\in\Lipzero(\R^m)$, integration by parts in \eqref{eq:wave} yields
\begin{equation}\label{eq:pairing}
 \pair{\mu_{k,\xi}}{f}=\int_U\rho(x)\cos(k\xi\cdot x)
                               \xi\cdot\nabla f(x)\dd x.
\end{equation}
In particular, $\norm{\mu_{k,\xi}}\leq1$. The function
\[
 f_{k,\xi}(x)=k^{-1}\sin(k\xi\cdot x)
\]
is $1$-Lipschitz and vanishes at the base point. Testing with this
function gives
\[
 \norm{\mu_{k,\xi}}\geq\int_U\rho(x)\cos^2(k\xi\cdot x)\dd x
       \longrightarrow\tfrac12
\]
by the Riemann--Lebesgue lemma. This establishes \eqref{eq:normbounds}.

Now let $T=J^*$ under the canonical dual identifications, and fix a
representation $\lambda,B$ as in Lemma~\ref{lem:measure}. Since $n<m$,
for each $(x,z)$ where $B$ is defined, the range of $B(x,z)$ is a proper
linear subspace of $\R^m$. Its intersection with $S^{m-1}$ has surface
measure zero. The incidence set
\[
 \{(x,z,\xi):\xi\in\ran B(x,z)\}
\]
is measurable: the distance to the range is the infimum of the
countable family $|\xi-B(x,z)q|$, for $q\in\mathbb Q^n$.
Here one may take a measurable representative of $B$ defined everywhere.
Fubini's theorem gives, for almost every $\xi\in S^{m-1}$,
\begin{equation}\label{eq:transverse}
   \xi\notin\ran B(x,z)\quad\text{for }\lambda\text{-a.e. }(x,z).
\end{equation}
Fix such a $\xi$ for the remainder of the argument. Importantly, this
choice is made independently of the sequence of test functions below.

For an arbitrary sequence $g_k\in\cct(\R^n)$ with
$\norm{\nabla g_k}_\infty\leq1$, set $f_k=g_k^\circ$ and let $h_k$
be the sequence from Lemma~\ref{lem:localization}. We have
$\norm{h_k}_{L^\infty(\lambda;\R^n)}\leq1$. Since $\lambda$ is a finite
Radon measure on a second countable locally compact metric space,
$L^1(\lambda;\R^n)$ is separable. By the Banach--Alaoglu theorem and
weak-star metrizability on bounded sets, every subsequence of $(h_k)$
has a further weak-star convergent subsequence, say with limit $h$.
By Lemma~\ref{lem:localization}, $Bh\in\R\xi$ $\lambda$-a.e.
On the other hand, $Bh\in\ran B$ pointwise wherever $B$ and $h$ are
defined. Condition \eqref{eq:transverse} implies
\[
    \R\xi\cap\ran B(x,z)=\{0\}
    \quad\text{for }\lambda\text{-a.e. }(x,z).
\]
Thus every such limit satisfies $Bh=0$ $\lambda$-a.e.

By \eqref{eq:pairing}, the adjoint identity, and
\eqref{eq:representation}, we have
\begin{equation}\label{eq:adjointpairing}
 \pair{J\mu_{k,\xi}}{f_k}
   =\int_{U\times\R^n}\rho(x)\xi^{\mathsf T} B(x,z)h_k(x,z)
                      \dd\lambda(x,z).
\end{equation}
The test $\rho B^{\mathsf T}\xi$ belongs to $L^1(\lambda;\R^n)$.
Along every weak-star convergent subsequence the right side converges
to zero, because $Bh=0$. The subsequence principle consequently gives
$\pair{J\mu_{k,\xi}}{g_k^\circ}\to0$ for every sequence of smooth tests
with $\norm{\nabla g_k}_\infty\leq1$.

Finally, $J\mu_{k,\xi}\in X_n$, so Lemma~\ref{lem:norming} applies to
it. For each $k$ one may choose a smooth compactly supported $g_k$
with $\norm{\nabla g_k}_\infty\leq1$ such that
\[
  \norm{J\mu_{k,\xi}}\leq |\pair{J\mu_{k,\xi}}{g_k^\circ}|+k^{-1}.
\]
The preceding conclusion for arbitrary sequences of tests now gives
\eqref{eq:vanishing}. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $m\leq n$, the maps $i:\R^m\to\R^n$, $i(x)=(x,0)$, and
$p:\R^n\to\R^m$, $p(x,y)=x$, are pointed and $1$-Lipschitz.
They induce contractive linear maps $\widehat i:X_m\to X_n$ and
$\widehat p:X_n\to X_m$ by $\widehat i\delta_x=\delta_{i(x)}$ and
$\widehat p\delta_z=\delta_{p(z)}$. The relation
$\widehat p\widehat i=I_{X_m}$ follows on point evaluations and hence
by continuity. Therefore $\widehat i$ is an isometry onto the range of
the norm-one projection $\widehat i\widehat p$. This proves
$(1)\Rightarrow(2)$, and $(2)\Rightarrow(3)$ is immediate.

Suppose instead that $m>n$ and $J:X_m\to X_n$ were an isomorphic
embedding. There would be $c>0$ such that $\norm{Ju}\geq c\norm{u}$
for all $u\in X_m$. Choose any direction satisfying
\eqref{eq:vanishing} in Theorem~\ref{thm:oscillation}; then
\eqref{eq:normbounds} contradicts this lower bound. Hence
$(3)\Rightarrow(1)$. Finally, a linear isomorphism gives embeddings
in both directions, so the equivalence also proves the last assertion.
\end{proof}

\section*{Acknowledgments}
The author used OpenAI's GPT-6.2 Astra to assist with mathematical exploration,
the development and checking of proofs, and the presentation of arguments. The author takes full responsibility for the mathematical content and any
remaining errors.

\end{document}